\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,booktabs}
\usepackage[margin=1.12in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Simulating a noisy qubit translation on the original carriers},pdfauthor={Mark Gladden - Astra models}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\D}{\mathcal D}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}

\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\cR}{\mathcal R}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\bin}{\operatorname{Bin}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Simulating a noisy qubit translation on the original carriers}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A one-site translation can be routed by parallel block rotations if the last qubit of each block is blank. We show how to create those blanks from the noise in the target channel, without supplying extra carriers. The target on a tiled ring is a right shift after independent qubit depolarization with fixed retained fraction strictly between zero and one third. We factor the noise through a polarized intermediate channel and coherently encode the low-weight half of each odd block in one fewer qubit. A binomial tail controls the global diamond error, including inputs entangled with a reference. On compatible tilings, logarithmic block size suffices at fixed retained fraction. Replacing each exact reset by finite damping gives a bounded-strength, time-dependent Markovian implementation with logarithmic block support and duration; its Hamiltonians may act on entire blocks. A matching order of block-size growth is necessary for independent strict block compressions before a common decoder. This converse does not cover the finite-damping circuit or arbitrary local circuits.
\end{abstract}

\section{A blank is useful only if it can be made}
Consider two consecutive triples of qubits. If after encoding their contents are
$(a,b,0\mid c,d,0)$, right rotation within each triple gives
$(0,a,b\mid 0,c,d)$, exactly what a global one-site shift would give.
Here $a,b,c,d$ denote quantum carriers, not classical values: their joint state may be entangled. The argument fails if the two apparent zeros carry any information about that state. It also says nothing about a ring on which all six input qubits were in use. Figure~\ref{fig:route} shows which sites form each decoder block.
\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{figures/routing.pdf}
\caption{\textbf{The two partitions of a six-site ring.} The upper outlines group the encoded triples. Arrows follow the four memory carriers under the parallel rotations. The lower outlines group the shifted decoder triples, reading the last one across the periodic seam: site $(0)$ is a second drawing of site~0, not a seventh carrier. The two blanks are guaranteed to be identical pure states only in the ideal-reset construction.}
\label{fig:route}
\end{figure}

We now allow every input carrier to contain unknown data. On $N$ original qubits let $\cS_N$ shift the ring one step to the right and set
\begin{equation}\label{eq:target}
 \Phi_{\lambda,N}=\cS_N\circ\D_\lambda^{\otimes N},
 \qquad \D_\lambda(X)=\lambda X+(1-\lambda)\tr(X)I/2 .
\end{equation}
The shift commutes with the noise. The objective is to simulate the entire map, not just its one-site marginals, and without knowing the input. Each gate is a completely positive trace-preserving map (channel) on contiguous sites. Each gate may use a fresh private environment, discarded before the next layer. Only the original carrier qubits pass between gates: no shared ancillas, random seed or classical record accompanies them. The schedule and all maps are fixed in advance; deterministic here does not mean unitary.

Distances are unhalved. For channels $L_1,L_2$, $\norm{L_1-L_2}_\diamond$ is the supremum of $\norm{((L_1-L_2)\otimes\id_R)(\rho)}_1$ over input states with any reference $R$. A reference as large as the input suffices. All block estimates below are in this convention. The reference therefore includes the other blocks when a single block is replaced inside a circuit.

\begin{theorem}[A translation using two block partitions]\label{th:main}
Fix $0<\lambda<1/3$. For integers $m\ge1$ and $k\ge0$, let $n=2k+1$ and tile a periodic ring of $N=mn$ qubits by $m$ consecutive $n$-site blocks. Write
\begin{align}
 q&=\frac{2\lambda}{1+\lambda}, &
 p_n&=\Pr\{\bin(n,q)\ge k+1\},\\
 \eta_n&=\min\{2,2\sqrt{p_n}+p_n\},&
 h_\lambda&=4q(1-q)=\frac{8\lambda(1-\lambda)}{(1+\lambda)^2}<1 .\label{eq:h}
\end{align}
There is a deterministic circuit $\cC_n$ of channels on the original carriers, first on the given partition and then on its translate by one site, satisfying
\begin{equation}\label{eq:global}
 \norm{\cC_n-\Phi_{\lambda,N}}_\diamond
 \le \min\{2,m\eta_n\},
 \qquad \eta_n\le 3 h_\lambda^{n/4}.
\end{equation}
Before the routing step each block factors through an actual memory of $n-1$ qubits. In particular, for $0<\delta<1$, the bound is at most $\delta$ if $n\ge 4\log(3m/\delta)/\log(1/h_\lambda)$.
\end{theorem}
The tiling matters in the resource count. For a chosen $m$ one may take the least odd $n$ meeting the sufficient bound and put $N=mn$. Then $n=O_\lambda(\log(N/\delta))$. For a prescribed $N$, the displayed finite-size theorem applies to its odd block divisors; rounding a real number need not produce such a divisor.

We first exhibit a physical factorization of the depolarizing channel. Its intermediate output has a uniform excitation bias even when the input is unknown. This makes the half-dimensional low-weight subspace an effective memory. After proving the routing identity, we replace the ideal reset with a Lindblad segment and give a lower bound for architectures that actually reduce each block's dimension.

\paragraph{Relation to previous work.}
The one-dimensional index distinguishes reversible shifts from circuits of partitioned unitaries \cite{gnvw}; it does not classify our noisy finite-ring maps. For locally purified homogeneous matrix-product channels, Stucchi et al.\ obtain a depth-two circuit for the purifying isometry after blocking \cite[Thm.~1]{scts}. Its intermediate wire dimensions may differ from the original local dimensions. A depth-two isometric representation therefore does not, by itself, give two layers of channels on the same physical qubits.

Reversible majority compression is used to cool initially biased bits \cite{kaye}. The cooling and shifting schedule of Trivedi and Cirac replenishes auxiliary qubits in a computation \cite[Fig.~2]{tc}. Here, instead, the input need not be biased: a physical factor of the target noise supplies a bias, and the remaining factor restores the target after routing. Kato asks when channel outputs admit \emph{exact} compression and recovery \cite[Sec.~VI-C]{kato}. Kuroiwa and Leung permit finite local error in blind compression of an ensemble \cite{kl}. In the present problem the encoder acts on the input to simulate a specified channel, and the error criterion is global and uniform. In particular, agreement of an ensemble average on small output regions would not suffice.

Aasen et al.\ implement a logical translation by measurements using initialized ancillas and outcome-dependent Pauli corrections \cite[Sec.~2.4]{ahlm}. Here the target acts on every carrier. The damping followed by raising in Lemma~\ref{lem:factor} is the half-excited-bath specialization of the generalized amplitude-damping decomposition of Khatri, Sharma and Wilde \cite[Eq.~(86)]{ksw}; the final dephasing makes the contraction isotropic. A different noise primitive, stochastic replacement by a fixed state, appears in quantum reset models \cite[Eq.~(2.2)]{hj}. Concentrating a biased auxiliary register into a half-dimensional subspace to obtain a nearly pure qubit also has a precedent \cite{tv}.

Classical soft covering approximates an output distribution with a fixed codebook \cite[Thm.~1]{cuff}, and for mixtures of Pauli errors the mixing weights determine channel distinguishability \cite{sacchi}. These are ingredients for alternative compression arguments; a decoder label, if used here, must fit in the same memory as the retained qubits. Our construction instead gives an explicit majority permutation, a finite error bound and a damping schedule on the original carriers. The signed inverse-depolarizer coefficients used in Theorem~\ref{th:lower} are known \cite[Lemma~14]{jww}; the converse concerns independent strict reductions before a common decoder, not the invertible damping schedule.

\section{Depolarization through a polarized output}
Let $\A_q$ be amplitude damping with excited-state \emph{survival} probability $q$. Its Kraus operators are
\[
 K_0=\ket0\bra0+\sqrt q\ket1\bra1,
 \qquad K_1=\sqrt{1-q}\ket0\bra1 .
\]
Write $U_v=\Ad_X\circ\A_v\circ\Ad_X$ for amplitude raising, with $X$ the Pauli bit flip and $\Ad_W(Y)=WYW^\dagger$. Let $Z_s$ be dephasing with transverse multiplier $s$, i.e., a mixture of $I$- and $Z$-conjugations with weights $(1+s)/2$ and $(1-s)/2$.

\begin{lemma}[A biased factor]\label{lem:factor}
For $q=2\lambda/(1+\lambda)$ and $v=(1+\lambda)/2$, put
$\B_\lambda=Z_{\sqrt\lambda}\circ U_v$. Then $\D_\lambda=\B_\lambda\circ\A_q$ and
$\A_q^*(\ket1\bra1)=q\ket1\bra1\le qI$.
\end{lemma}
\begin{proof}
On Bloch vectors $\A_q$ scales $x,y$ by $\sqrt q$ and sends $z$ to $qz+1-q$. Raising scales $x,y$ by $\sqrt v$ and sends $z$ to $vz-(1-v)$. Their longitudinal multiplier is $vq=\lambda$ and the offset $v(1-q)-(1-v)$ vanishes. The last dephasing gives transverse multiplier $\sqrt{\lambda vq}=\lambda$. The adjoint effect follows directly from $K_0,K_1$.
\end{proof}

The inequality $q<1/2$ holds precisely for $\lambda<1/3$. This limit is intrinsic to this choice of first factor. If $\D_\lambda=B\circ\A_r$ for $r>0$, linear invertibility forces $B=\D_\lambda\circ\A_r^{-1}$. On the Bloch vector $z=-1$, the output has $z=-\lambda(2-r)/r$. Positivity requires $r\ge 2\lambda/(1+\lambda)$, attained by Lemma~\ref{lem:factor}. This calculation only constrains intermediate amplitude damping. It gives no general threshold for simulation.

Let $P$ project onto computational strings of weight at most $k$, and $Q=I-P$. Complementation pairs its range with the range of $Q$, so both have dimension $2^{n-1}$.
\begin{lemma}[Worst-input tail]\label{lem:tail}
$(\A_q^{\otimes n})^*(Q)\le p_n I$, with equality of the largest eigenvalue and $p_n$. For $q<1/2$, $p_n\le h_\lambda^{n/2}$.
\end{lemma}
\begin{proof}
The adjoint of each one-site damping map preserves the diagonal algebra. The diagonal entry of the effect at a word of weight $w$ equals $\Pr\{\bin(w,q)\ge k+1\}$: each of its ones survives independently on a basis input, and zeros cannot become ones. Adding one Bernoulli trial cannot lower this probability. The largest entry is attained at $w=n$. This is an operator inequality, so its expectation bounds the failure probability of every input, including the reduced state of a correlated input. For a binomial variable $Y$ with $n$ trials,
\[
 \Pr(Y>n/2)\le e^{-tn/2}(1-q+qe^t)^n\quad(t>0).
\]
Taking $e^t=(1-q)/q$ gives $(2\sqrt{q(1-q)})^n$.
\end{proof}

\section{Compression and transport}
Write $\bar x$ for the bitwise complement and $M(x)=\mathbf 1_{\{|x|>n/2\}}$ for the majority. Define a basis permutation
\begin{equation}\label{eq:majority}
 V\ket x=\ket{x_1\oplus x_n,\ldots,x_{n-1}\oplus x_n,M(x)} .
\end{equation}
The first $n-1$ bits specify $\{x,\bar x\}$. Exactly one element of this pair has majority zero. Thus $V$ is unitary, and it sends $P$ onto the full subspace with final bit zero. No observation of $x$ or of its Hamming weight is required. Let $\cR_0$ denote the one-qubit channel $Y\mapsto\tr(Y)\ket0\bra0$. Define the encoder $E$ and decoder $G$ by
\begin{equation}\label{eq:eg}
 E=(\id^{\otimes(n-1)}\otimes\cR_0)\circ\Ad_V\circ\A_q^{\otimes n},
 \qquad G=\B_\lambda^{\otimes n}\circ\Ad_{V^\dagger}.
\end{equation}
In particular, $E$ is a channel to $n-1$ qubits (trace out the last carrier after $V$) followed by insertion of a fixed state on that same, now available, carrier. Neither the input nor the circuit model supplies a blank.

\begin{proposition}[Block error]\label{prop:err}
$\norm{G\circ E-\D_\lambda^{\otimes n}}_\diamond\le\eta_n$.
\end{proposition}
\begin{proof}
Conjugating the reset by $V$ gives a channel $F$ whose action on any operator $Y$ is
\begin{equation}\label{eq:fold}
 F(Y)=PYP+X^{\otimes n}QYQX^{\otimes n}.
\end{equation}
Indeed, the reset removes coherence between different last bits in the image of $V$. It leaves the low sector unchanged and maps a high-sector word back to its complement without distinguishing the other bits. These statements on matrix units give \eqref{eq:fold}.

For a joint input $\rho$, set $\sigma=(\A_q^{\otimes n}\otimes\id_R)(\rho)$, suppress identities on $R$, and let $p=\tr(Q\sigma)\le p_n$. One has $\norm{\sigma-P\sigma P}_1\le 2\sqrt p$. For example, purify $\sigma$ to a unit vector $u$, set $w=Pu$, and expand
$uu^\dagger-ww^\dagger=(u-w)u^\dagger+w(u-w)^\dagger$. Each rank-one trace norm is the product of the vector norms, $\norm{u-w}=\sqrt p$, and partial trace is contractive on Hermitian operators. The second term of \eqref{eq:fold} is positive of trace $p$, also with the reference present. Hence
$\norm{(F\otimes\id_R)(\sigma)-\sigma}_1\le 2\sqrt p+p$. Apply $\B_\lambda^{\otimes n}$, which cannot increase this distance, and take the supremum. The distance between channels is also at most two. Since $p_n\le 1$, Lemma~\ref{lem:tail} gives $2\sqrt{p_n}+p_n\le 3h_\lambda^{n/4}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $R$ right-rotate each original block by one position in parallel (we use $R$ for the corresponding channel). Every block's last carrier after $E^{\otimes m}$ is in the same pure state, in product with the entire remaining system. Both $R$ and $\cS_N$ move the first $n-1$ carriers of each block to precisely the same positions. Their only difference is which blank is placed in the first position of each original block. Thus $R\circ E^{\otimes m}=\cS_N\circ E^{\otimes m}$, also with a spectator reference. The decoder on the shifted partition is $G'=\cS_N\circ G^{\otimes m}\circ\cS_N^{-1}$. These shifts specify its supports, not two extra global gates. The implemented circuit obeys
\begin{equation}\label{eq:route}
 \cC_n=G'\circ R\circ E^{\otimes m}=\cS_N\circ(G\circ E)^{\otimes m}.
\end{equation}
Replace each factor $G\circ E$ in turn by $\D_\lambda^{\otimes n}$. The unchanged factors have diamond norm one, so the resulting telescoping bound is $m\eta_n$ by Proposition~\ref{prop:err}. The rotation and encoding act on the same partition and may be taken as one block channel. This leaves two layers. Solving $3mh_\lambda^{n/4}\le\delta$ proves the sufficient size bound.
\end{proof}

\paragraph{A finite certificate.}
Take $\lambda=10^{-6}$ and $n=5$, so $q<u=2\cdot10^{-6}$. Then
\[
 p_5<10u^3+5u^4+u^5<(9\cdot10^{-9})^2,
 \qquad \eta_5<1.80000001\cdot10^{-8}.
\]
These are rational comparisons before the last square root is bounded. Thus the product channel $\D_\lambda^{\otimes 5}$ can be simulated through four qubits to this accuracy, uniformly over references. Simply replacing its outputs by maximally mixed qubits cannot achieve this: on one site, applying $\D_\lambda$ or $\D_0$ to half of a Bell pair gives trace-norm difference $3\lambda/2$. Tracing out the other four outputs yields that one-site lower bound on the five-site replacement error. The exponential estimate is not uniform in the retained fraction: $1-h_\lambda=((1-3\lambda)/(1+\lambda))^2$ vanishes quadratically as $\lambda$ approaches $1/3$ from below. Figure~\ref{fig:bounds} compares the block bound at different sizes with finite tests of the compressor.
\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{figures/bounds.pdf}
\caption{\textbf{Bounds and finite checks for a single block.} (A) Values of the binomial upper bound $\eta_n$ for $\lambda=0.1,0.2,0.3$. Lines connect the four listed sizes only. These are not measured errors. (B) For $n=3$, diamonds mark $\eta_3$; open circles are the largest output trace-norm differences from 12 sampled pure inputs per $\lambda$, each with a reference qubit. They are not diamond-norm estimates. Horizontal positions in both panels label discrete settings. For an $m$-block ring the ideal-circuit upper bound is $\min\{2,m\eta_n\}$.}
\label{fig:bounds}
\end{figure}

\section{A Markovian schedule without exact resets}
A bounded generator cannot implement a singular reset in finite time. We replace it by damping in a piecewise Lindblad evolution on the original carriers. Each active Hamiltonian may act on its whole block; we do not count the cost of a nearest-neighbor decomposition.

\begin{theorem}[Finite damping]\label{th:mark}
Under the assumptions of Theorem~\ref{th:main}, let $0<s<1$. There is a CP-divisible, linearly invertible circuit $\cC_{n,s}$ with
\begin{equation}\label{eq:fin}
 \norm{\cC_{n,s}-\Phi_{\lambda,N}}_\diamond\le m\eta_n+3m\sqrt{s}.
\end{equation}
With each active block Hamiltonian of norm at most one and the one-site rates below, the following duration suffices:
\begin{equation}\label{eq:time}
 3\pi+\log(1/q)+\log(1/v)+\tfrac12\log(1/\lambda)+\log(1/s).
\end{equation}
For $0<\delta<1$, if $m\eta_n\le\delta/2$ and $s=(\delta/(6m))^2$, the error is at most $\delta$. Taking the least odd $n\ge 4\log(6m/\delta)/\log(1/h_\lambda)$ gives support and duration $O_\lambda(\log(N/\delta))$ on the resulting tilings.
\end{theorem}
\begin{proof}
Replace only $\cR_0$ in each $E$ by $\A_s$. To see that $\norm{\A_s-\cR_0}_\diamond\le 2\sqrt s+s$, let $\sigma$ be any output of $\A_s\otimes\id_R$. Its weight on the final bit one is $p\le s$. The projection estimate in Proposition~\ref{prop:err} gives a cost $2\sqrt p$ to keep only the zero sector. The reset adds the one-sector diagonal block back into the zero sector at trace cost $p$. Resetting after damping equals resetting the original input, including its reference marginal. Thus $2\sqrt s+s\le3\sqrt s$ bounds this replacement. Telescoping over all resets gives distance at most $3m\sqrt s$ from the ideal circuit. We use the routing identity \eqref{eq:route} \emph{only} for the ideal circuit, since a finite damping step need not produce a product blank.

For a jump $L$, write $\mathcal L_L(Y)=LYL^\dagger-\tfrac12\{L^\dagger L,Y\}$. For $L=\ket0\bra1$ the excited population and the coherence decay by $e^{-t}$ and $e^{-t/2}$, respectively. This realizes $\A_q$ at $t=\log(1/q)$ and $\A_s$ at $t=\log(1/s)$. The adjoint jump realizes $U_v$ at $t=\log(1/v)$. The generator $Y\mapsto(ZYZ-Y)/2$ realizes $Z_{\sqrt\lambda}$ at $t=\tfrac12\log(1/\lambda)$. Finally, each block unitary $W$ has a Hermitian logarithm $H$ with $W=e^{-iH}$ and $\norm H\le\pi$. The term $H/\pi$ realizes $W$ in time $\pi$.

Apply the following operations in order, parallelizing disjoint copies within each step:
\[
 \A_q\ ;\quad V\ ;\quad \A_s\text{ on last sites}\ ;\quad
 R\ ;\quad V^\dagger\text{ on shifted blocks}\ ;\quad U_v\ ;\quad Z_{\sqrt\lambda}.
\]
Only the three unitary steps use block Hamiltonians. Within a step at most one such term meets a given site. Adding the durations gives \eqref{eq:time}. Every interval of this evolution has a channel propagator, since it is a composition of Lindblad semigroup segments. Each finite matrix exponential has a linear inverse (not necessarily positive). This proves the asserted divisibility and invertibility.
\end{proof}

\section{A lower bound when the blocks really compress}
The exact-reset circuit loses an input distinction in every block. A joint decoder cannot recover such a distinction even if it is allowed unrestricted range. Repetition on independent blocks gives a quantitative obstruction for this architecture.

\begin{theorem}[Product bottlenecks]\label{th:lower}
Suppose a simulator on $N=mn$ qubits has the form $J\circ(\bigotimes_{i=1}^m E_i)$, with $E_i$ a channel from $n$ qubits to a memory of Hilbert dimension $M_i<2^n$ and $J$ an arbitrary channel on the combined memories. No information about the inputs bypasses those memories. For $0<\lambda<1/3$ set $b=(3-\lambda)/(2\lambda)$. Its diamond error $\epsilon$ for \eqref{eq:target} satisfies
\begin{equation}\label{eq:low}
 \epsilon\ge 1-(1-b^{-2n})^{m/2}.
\end{equation}
In particular, achieving error at most $0<\delta<1$ requires
\begin{equation}\label{eq:nlow}
 n\ge\frac{\log m-\log\bigl(2\log(1/(1-\delta))\bigr)}{2\log b}.
\end{equation}
\end{theorem}
\begin{proof}
Absorb the inverse output shift into $J$, which preserves the distance. The Hermitian domain of $E_i$ has real dimension $4^n>M_i^2$. Choose a nonzero Hermitian kernel vector $Y_i$ and scale it to trace norm one. Trace preservation forces $\tr Y_i=0$. Its positive and negative parts each have trace $1/2$, so $\rho_{i,+}=2Y_{i,+}$ and $\rho_{i,-}=2Y_{i,-}$ are states with identical encoded outputs.

We use the inverse only as a linear map: its diamond norm (the completely bounded trace norm) bounds the trace norm amplification of an arbitrary operator, not just that of a state. On one site the inverse of $\D_\lambda$ acts as the identity on $I$ and multiplies the three traceless Pauli matrices by $1/\lambda$. Equivalently it is the signed sum of Pauli conjugations with coefficients
\[
 a_I=(1+3/\lambda)/4,\qquad a_X=a_Y=a_Z=(1-1/\lambda)/4.
\]
Its diamond norm is at most the sum of absolute coefficients. Acting on half of a Bell pair gives four orthogonal signed Bell projectors and attains that sum, namely $b$. It follows that $\norm{(\D_\lambda^{-1})^{\otimes n}}_\diamond\le b^n$. For $\tau_{i,\pm}=\D_\lambda^{\otimes n}(\rho_{i,\pm})$, we therefore have
\[
 \tfrac12\norm{\tau_{i,+}-\tau_{i,-}}_1
 =\norm{\D_\lambda^{\otimes n}(Y_i)}_1\ge b^{-n}.
\]
Indeed, applying the inverse to $\D_\lambda^{\otimes n}(Y_i)$ recovers an operator of trace norm one. Since the encoder identifies the two states, the triangle inequality gives error at least $b^{-n}$ for any single-block decoder.

For a product of hidden pairs use \emph{root} fidelity $f(a,c)=\norm{\sqrt a\sqrt c}_1$. The trace-distance inequalities \cite{fvg} are
$1-f(a,c)\le\norm{a-c}_1/2\le\sqrt{1-f(a,c)^2}$.
Each block pair has $f(\tau_{i,+},\tau_{i,-})\le\sqrt{1-b^{-2n}}$. On the all-plus and all-minus product inputs the encoded states are identical. The simulator therefore outputs a common state $\omega$. Fidelity is multiplicative, so for $\tau_\pm=\bigotimes_i\tau_{i,\pm}$ we have
\[
 1-(1-b^{-2n})^{m/2}
 \le \tfrac12\norm{\tau_+-\tau_-}_1
 \le \tfrac12\bigl(\norm{\tau_+-\omega}_1+\norm{\tau_--\omega}_1\bigr)\le\epsilon .
\]
If $\epsilon\le\delta$, rearranging gives
$b^{-2n}\le 1-(1-\delta)^{2/m}\le 2\log(1/(1-\delta))/m$ by $1-e^{-x}\le x$, proving \eqref{eq:nlow}.
\end{proof}
At fixed $\delta<1$ this lower bound grows logarithmically in $m$. At small $\delta$ its numerator is $\log(m/\delta)-O(1)$. The leading exponents in the upper and lower bounds need not agree. A general circuit need not contain a simultaneous layer of strict dimension reductions. In particular the finite-damping circuit of Theorem~\ref{th:mark} has no such bottleneck. Closeness to a circuit with a bottleneck does not give the finite-damping circuit an exact kernel.

\section{What the compressor does not preserve}
A depolarizing qubit channel at the stated noise level is entanglement-breaking. For example, at $\lambda=1/3$ it is the equal mixture of the three Pauli-basis measurement-and-repreparation channels. For smaller positive $\lambda$ one mixes this channel with complete depolarization. This property of the \emph{target} is not a property required of a simulator. The construction uses an $(n-1)$-qubit memory. At $n=1$ the encoder resets its only carrier, so the block channel is constant.

The following three-site block channel cannot be simulated exactly through a classical memory. Take $n=3$, $\lambda=3/10$, and let $J_T=\sum_{x,y=0}^7\ket x\bra y\otimes T(\ket x\bra y)/8$ be the normalized input-first Choi matrix of $T=G\circ E$. Use basis index $8x+a$ for input $x$, output $a$, starting at zero. The principal submatrix of the partial transpose on output at ordered indices $(3,10,17,24,60)$ is
\begin{equation}\label{eq:pt}
 \frac{1}{64000}
 \begin{pmatrix}
 637&546&546&0&0\\
 546&637&468&546&0\\
 546&468&637&546&0\\
 0&546&546&637&216\\
 0&0&0&216&1141
 \end{pmatrix}.
\end{equation}
To obtain these entries, for $i=8x+a$ and $j=8y+b$ evaluate $\bra bT(\ket x\bra y)\ket a/8$ using \eqref{eq:fold}. On a differing bit, damping multiplies the off-diagonal unit by $\sqrt q$; the final raising and dephasing multiply it by $\sqrt{v\lambda}$, giving net $\lambda$. On common ones, sum over simultaneous decays before folding. Discard pairs with different majority and complement both surviving high-sector words. On their common zeros, sum over simultaneous raises after folding. The per-bit decay and raise probabilities are $1-q$ and $1-v$, respectively. After the two square-root factors on each differing bit are multiplied, every surviving summand is rational. For $w=(-5,4,4,-6,1)^{\mathsf T}$ the squared norm is $94$; the quadratic form of \eqref{eq:pt} on $w$ is $-2333/6400$, so its normalized expectation is $-2333/601600$. The negative sign excludes separability of $J_T$. Any channel that factors through a classical memory is measure-and-prepare and thus entanglement-breaking, so it cannot equal this $T$. It says nothing about the existence of other, entanglement-breaking approximants at the same accuracy.

The finite comparison at $\lambda=10^{-6}$ and the negative expectation above test different features of the construction. Sample tests on reference-entangled inputs can check implementation and routing, but do not replace the supremum bound of Proposition~\ref{prop:err}. The proof gives neither an endpoint theorem at $\lambda=1/3$ nor a fixed microscopic range or time. How well an unrestricted local architecture can simulate the noisy translation under those stronger resource constraints is not decided by the product-memory lower bound.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}